\documentclass[pdflatex,sn-mathphys-num]{sn-jnl}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[title]{appendix}
\usepackage{etoolbox}
\usepackage{placeins}
\hypersetup{pdftitle={Uniqueness of the frustration-free state of the spin-2 AKLT model on the Husimi cactus},pdfauthor={Alexander Ross Cohen}}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{6pt \@plus1ex \@minus .2ex}{-1em}{\bmheadfont}}
\newcommand{\predate}{3~December 2026, corrected 26~December 2026 \qquad Version 1}
\newcommand{\predoi}{\href{https://doi.org/10.5281/zenodo.24801923}{doi:10.5281/zenodo.24801923}}
\patchcmd{\@maketitle}{{\printabstract\par}}{{\addressfont\centering\predate\quad{\small\predoi}\par}\vskip4pt{\printabstract\par}}{}{\errmessage{patch of maketitle failed}}
\makeatother

\theoremstyle{thmstyleone}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{thmstylethree}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{thmstyletwo}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Dstar}{\Delta_*}
\newcommand{\cA}{\mathfrak{A}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\id}{\mathbf{1}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Sph}{S^2}
\newcommand{\chk}[1]{\textsf{[#1]}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\Dom}{Dom}
\DeclareMathOperator{\sym}{sym}

\begin{document}

\title[Uniqueness of the frustration-free state of spin-2 AKLT on the Husimi cactus]{Uniqueness of the frustration-free state of the spin-2 AKLT model on the Husimi cactus}

\author*[1]{\fnm{Alexander Ross} \sur{Cohen}}\email{alexander.ross.cohen@gmail.com}

\affil*[1]{\orgname{Other Mindset Lab LLC}, \orgaddress{\city{Washington}, \state{DC}, \country{USA}}. ORCID: \href{https://orcid.org/0009-0006-2755-8313}{0009-0006-2755-8313}}

\abstract{\unboldmath The Husimi cactus is the line graph $L(T_3)$ of the infinite 3-regular tree $T_3$: a tree of corner-sharing triangles in which every site has four neighbours. We prove that the spin-2 Affleck--Kennedy--Lieb--Tasaki (AKLT) model on $L(T_3)$ has exactly one frustration-free state, that this state is pure, and that the kernel of its Gelfand--Naimark--Segal (GNS) Hamiltonian is spanned by the GNS vector. Its spin correlations are $\langle S_x\cdot S_y\rangle=9(-1/4)^{d(x,y)}$ for distinct sites, exactly. Truncated correlations decay exponentially in the distance from the convex hull of one support, at a rate of at most $0.675$ per triangle. None of this depends on computer-assisted spectral bounds: the proof reduces the frustration-free states to a classical model with pinned boundary spins, solved on the tree by an explicit contracting recursion. Combined with an earlier computer-assisted, unrefereed spectral gap $\Dstar\approx0.0052$ for line graphs of bipartite cubic graphs of girth at least six, the GNS Hamiltonian has spectrum in $\{0\}\cup[\Dstar,\infty)$ with $0$ a simple eigenvalue, and the Nachtergaele--Sims theorem gives exponential clustering of a single-site observable against any local observable. On the Cayley tree with the same spin and four neighbours per site the model is exactly at the threshold of N\'eel order; on the cactus the triangles move it strictly inside the disordered regime. Every constant of the proofs is checked by deposited scripts in exact or ball arithmetic. The proof was written with Claude agents; GPT-6 Astra (OpenAI) rederived it: its first run found an error, since corrected, and its second returned ``holds''.}


\maketitle

\section{Introduction and statement}\label{sec:intro}

The Lab's paper \cite{P7} proves, given the local bounds of an unrefereed computer-assisted certificate \cite{Anon26}, a gap $\Dstar\approx0.0052$ above every frustration-free state of the spin-2 AKLT model on $L(G)$, for every infinite simple cubic bipartite graph $G$ of girth at least~6 (its Theorem~D). The 3-regular tree $T_3$ is such a graph. Its line graph is the Husimi cactus. Section~7 of \cite{P7} notes that Theorem~D ``says nothing about how many'' frustration-free states there are. For the Husimi tree, this note settles that question.

\paragraph{Setting} Let $T_3$ be the infinite 3-regular tree. Its edges are the \emph{sites} $\Sigma$ of the model; two sites form a \emph{bond} if they share a vertex of $T_3$. For a vertex $v$ the three edges at $v$ form the triangle $T(v)$, and every bond lies in exactly one triangle. The graph distance on sites (the distance in $L(T_3)$) is written $d(x,y)$; for $x\neq y$ it is the number of triangles on the unique path of triangles from $x$ to $y$. Each site carries $V_2\cong\C^5$, the spin-2 representation, and each bond $b=\{x,y\}$ carries the projection $P_b$ onto total spin~4. We use the infinite-volume set-up of \cite[Sect.~5.2]{P7}: $\cA$ is the quasi-local algebra, a state $\omega$ is \emph{frustration-free} (FF) if $\omega(P_b)=0$ for every bond, $(\cH,\pi,\Omega)$ is its GNS triple, $D_0=\pi(\cA_{\rm loc})\Omega$, $\delta(A)=\sum_{b\cap\operatorname{supp}A\ne\emptyset}[P_b,A]$, and $H_\omega$ is the closure of $H_0\pi(A)\Omega=\pi(\delta(A))\Omega$.

\begin{theorem}\label{thm:main}
For the spin-2 AKLT model on the Husimi cactus $L(T_3)$:
\begin{enumerate}
\item[(a)] There is exactly one frustration-free state $\omega_*$ on $\cA$. For every local $A$, $\omega_*(A)=\mu(a_A)$, where $a_A$ is any symbol of $A$ (Definition~\ref{def:symbol}) and $\mu$ is the free measure of Definition~\ref{def:free}.
\item[(b)] $\omega_*$ is pure, and $\ker H_{\omega_*}=\C\Omega$.
\item[(c)] For distinct sites $x,y$ and $a,b\in\{1,2,3\}$, $\omega_*(S^a_xS^b_y)=3\,\delta_{ab}(-1/4)^{d(x,y)}$; in particular $\omega_*(S_x\cdot S_y)=9\,(-1/4)^{d(x,y)}$.
\item[(d)] (Exponential decay.) Let $H$ be a finite subtree of $T_3$, $X(H)$ the set of sites with an endpoint in $H$, and $k\ge2$. Let $A\in\cA_{X(H)}$ and $B\in\cA_Z$, where $Z$ is a finite set of sites each of which has an endpoint at distance at least $k$ from $H$ in $T_3$. If $\varepsilon_k:=\big(1+\sqrt{32/5}\;\rho^{\,k-2}\big)^{|V(H)|+2}-1<1$ with $\rho=0.675$, then
\[
|\omega_*(AB)-\omega_*(A)\omega_*(B)|\le 2\|a_A\|_\infty\|a_B\|_\infty\,\frac{\varepsilon_k}{1-\varepsilon_k}.
\]
\item[(e)] (With Theorem~D of \cite{P7}; computer-assisted.) $\spec H_{\omega_*}\subset\{0\}\cup[\Dstar,\infty)$, and $0$ is a simple eigenvalue. For $x\in\Sigma$, a finite $Y\subset\Sigma\setminus\{x\}$, $A\in\cA_{\{x\}}$, $B\in\cA_Y$ and every $\lambda>0$,
\[
\begin{gathered}
|\omega_*(AB)-\omega_*(A)\omega_*(B)|\le 2\|A\|\|B\|\Big(1+\frac{2|Y|}{\pi}+\frac{1}{\sqrt{\pi\mu\, d(x,Y)}}\Big)e^{-\mu\, d(x,Y)},\\
\mu=\frac{\Dstar\lambda}{20000\,e^{\lambda}+\Dstar};
\end{gathered}
\]
with $\Dstar=11(2-\sqrt3)(59-3\sqrt{313})/3360\in[0.0051971299,\,0.0051971300]$ \cite{P7}; at $\lambda=1$, $\mu\ge9.55\cdot10^{-8}$.
\end{enumerate}
\end{theorem}

\paragraph{Status} Parts (a)--(d) use no computer-assisted spectral bound. Their constants are derived below, by hand except the factor $0.675$ in (d), which rests on an exact rational branch-and-bound, and are checked in exact or ball arithmetic (Table~\ref{tab:checks}); uniqueness itself needs only the hand-derived factor $\frac{37}{38}$. Part~(e) rests on Theorem~D of \cite{P7}, which assumes the local bounds (a)--(c) of \cite{Anon26}. Existence of FF states (Theorem~D(a) of \cite{P7}) uses only \cite[Lemma~2.1]{P7} and weak-$*$ compactness, not the certificate. The argument follows a scoping report by an earlier Claude Opus~5.5 agent \cite{Memo}; Section~\ref{sec:notclaimed} lists the corrections made to it and describes the two checks of this note by GPT-6 Astra (OpenAI): the first found an error, since corrected, and the second, on the corrected text, returned ``holds''; both took Theorem~D of \cite{P7} as given.

\paragraph{Idea} By the Arovas--Auerbach--Haldane representation \cite{AAH88}, as used by Kennedy, Lieb and Tasaki \cite{KLT88} and by Jackson, Nachtergaele and Young \cite{JNY26}, the restriction of any FF state to a finite volume is an average, over the boundary spins, of a classical measure with weight $\prod_b(1-n_x\cdot n_y)$ and pinned boundary spins (Section~\ref{sec:R}). On the cactus the classical model is a vertex model on the tree $T_3$, with the triangle weight $w=(1-n_1\cdot n_2)(1-n_2\cdot n_3)(1-n_3\cdot n_1)$ at each vertex. A pinned boundary enters through ``messages'', functions of one spin of degree at most~2, and the triangle acts on them by an explicit rational map (Lemma~\ref{lem:step}). That map contracts in the $L^2$ norm of the non-constant part (Lemma~\ref{lem:contract}), so the boundary is forgotten at a geometric rate. This is the tree recursion of \cite[Sect.~4.2]{AKLT88} and \cite{FNW92} for Cayley trees, transposed to a tree of triangles. Laumann, Parameswaran, Sondhi and Zamponi \cite{LPSZ10} use the same mapping to a classical model and the same tree recursion for AKLT models on locally tree-like graphs of fixed connectivity~$z$ with $M$ singlets per bond (spin $zM/2$): the Bethe lattice and random regular graphs. They do not treat cacti. Jackson \cite{Jac25} gives conditions for long-range order on trees and on tree-like graphs generated by a finite cell; his cells are bipartite \cite[Sect.~4]{Jac25}, so trees of triangles are outside his results. On the Cayley tree their threshold is $M_c=2/(z-2)$, so the spin-2 model with four neighbours ($z=4$, $M=1$) is critical \cite[Sect.~III]{LPSZ10}. The Husimi cactus has the same local data, spin~2 and four neighbours per site. On that Cayley tree the frustration-free state is still unique \cite{FNW92}, but the model sits exactly at the threshold of N\'eel order (AKLT call $z=4$ marginal \cite[Sect.~4.2]{AKLT88}), where the influence of the boundary, summed over a generation, does not shrink; on the cactus it lies strictly inside the disordered regime. In the recursion the difference is one number. A single bond, of weight $1-n\cdot n'$, transfers the $l=1$ channel with factor $-\frac13$, so a site of the Cayley tree passes it to its three children with total factor $3\cdot\frac13=1$, the marginal value; a triangle transfers it with factor $-\frac14$ (Proposition~\ref{prop:channels}(iii)) to two sites, with total factor $2\cdot\frac14=\frac12$. With the same spin and coordination, the triangles move the model off the threshold.

\section{Symbols and the singlet identity}\label{sec:symbols}

We write $dn$ for the uniform probability measure on $\Sph$. As in \cite[eq.~(2.1)]{JNY26}, identify $V_2$ with the homogeneous polynomials of degree~4 in $(u,v)$, with
\[
\langle P,Q\rangle=\int_{\Sph}\overline{P(\zeta(n))}\,Q(\zeta(n))\,dn,\qquad \zeta(n)=\big(\cos\tfrac\theta2\,e^{i\phi/2},\ \sin\tfrac\theta2\,e^{-i\phi/2}\big)
\]
for $n=(\sin\theta\cos\phi,\sin\theta\sin\phi,\cos\theta)$. The integrand does not depend on the choice of phase, because $P$ and $Q$ have the same degree. This inner product is $\mathrm{SU}(2)$-invariant: the monomials $u^av^{4-a}$ are orthogonal with norms $a!(4-a)!/5!$, proportional to the Schwinger--Fock norms \chk{C5.1}. Since $V_2$ is irreducible, every invariant inner product on it, in particular the one of the Schwinger representation used in \cite[Sect.~2.1]{P7}, is a constant multiple of this one; the constant changes no projection, state or operator. The spin operators are $S^z=\frac12(u\partial_u-v\partial_v)$, $S^+=u\partial_v$, $S^-=v\partial_u$. On $V_2^{\otimes X}$ we use the product inner product, with one unit vector $n_x$ per site.

\begin{definition}\label{def:symbol}
For a bounded measurable $f$ on $(\Sph)^X$ let $T_f$ be the operator on $V_2^{\otimes X}$ with $\langle\Phi,T_f\Psi\rangle=\int f(n)\,\overline{\Phi(\zeta(n))}\Psi(\zeta(n))\,dn$. A \emph{symbol} of $A\in\cA_X$ is a bounded measurable $a_A$ on $(\Sph)^X$, depending only on the sites in $\operatorname{supp}A$, with $T_{a_A}=A$.
\end{definition}

\begin{lemma}[symbols]\label{lem:symbol}
(i) $T_1=\id$, and $T_{f\otimes g}=T_f\otimes T_g$ for functions of disjoint sets of sites. (ii) Every $A\in\cA_X$ has a symbol that is a polynomial of degree at most~4 in each $n_x$. For each finite $Y$ there is a constant $C_Y$ such that a fixed linear choice of symbols has $\|a_A\|_\infty\le C_Y\|A\|$ for all $A\in\cA_Y$. (iii) The function $3n^c$ is a symbol of $S^c$ ($c=x,y,z$). Hence $9\,n_x\cdot n_y$ is a symbol of $S_x\cdot S_y$ for $x\neq y$. (iv) For unit spinors, $|u_xv_y-v_xu_y|^2=\frac12(1-n_x\cdot n_y)$.
\end{lemma}

\begin{proof}
(i) is immediate from the product form of the integral. (ii) The map $f\mapsto T_f$ is $\mathrm{SU}(2)$-equivariant, rotations acting on functions and conjugation acting on operators. $\mathrm{End}(V_2)\cong\bigoplus_{l=0}^4V_l$ with each $V_l$ once, so by Schur the map sends the degree-$l$ harmonics either to $0$ or onto the $V_l$ component. It is nonzero for each $l\le4$, because $T_{P_l(n_z)}$ has a nonzero diagonal entry \chk{C5.3}. So single-site symbols exist, and by (i) products of them give symbols on $V_2^{\otimes X}$. A fixed linear right inverse on the finite-dimensional space $\cA_{\operatorname{supp}A}$ is bounded. (iii) is an exact computation of the $5\times5$ matrices \chk{C5.2}. (iv) For spinors $\zeta_x,\zeta_y\in\C^2$ and $n(\zeta)=(2\operatorname{Re}u\bar v,\,2\operatorname{Im}u\bar v,\,|u|^2-|v|^2)$, Lagrange's identity gives $|u_xv_y-v_xu_y|^2=\frac12\big(|\zeta_x|^2|\zeta_y|^2-n(\zeta_x)\cdot n(\zeta_y)\big)$ \chk{C5.4}, and $n(\zeta(n))=n$.
\end{proof}

This is the representation \cite[eq.~(2.8)]{JNY26}, which JNY attribute to \cite{AAH88}, referring to \cite{KLT88} for details. We use only the properties proved in Lemma~\ref{lem:symbol}. As \cite[Sect.~2.4]{JNY26} notes, $\|A\|\le\|a_A\|_\infty$, and the two norms are not uniformly equivalent as the support grows.

\section{(S): uniqueness implies purity and a one-dimensional kernel}\label{sec:S}

\begin{proposition}\label{prop:S}
Let $G$ be any graph for which the setting of Section~\ref{sec:intro} is defined. If there is exactly one FF state $\omega$, then $\omega$ is pure and $\ker H_\omega=\C\Omega$.
\end{proposition}

\begin{proof}
\emph{Purity.} If $\omega=t\omega_1+(1-t)\omega_2$ with $0<t<1$ and states $\omega_i$, then $0=\omega(P_b)=t\omega_1(P_b)+(1-t)\omega_2(P_b)$ with both terms $\ge0$, so the $\omega_i$ are FF and equal $\omega$. So $\omega$ is an extreme point of the state space, that is pure, and $\pi$ is irreducible \cite{BR87}.

\emph{A quadratic-form inequality.} Let $\xi=\pi(A)\Omega\in D_0$ and let $E'$ be a finite set of bonds containing those that meet $\operatorname{supp}A$. Then $H_0\xi=\pi(H_{E'})\xi$, as in \cite[Thm.~D, Step~4]{P7}. If a bond $b\notin E'$, then $P_b$ commutes with $A$, so $\pi(P_b)\xi=\pi(A)\pi(P_b)\Omega=0$, since $\|\pi(P_b)\Omega\|^2=\omega(P_b)=0$. Hence $\langle\xi,H_0\xi\rangle=\sum_{b}\|\pi(P_b)\xi\|^2$, the sum running over \emph{all} bonds. For $\psi\in\Dom H_\omega$ choose $\xi_n\in D_0$ with $\xi_n\to\psi$ and $H_0\xi_n\to H_\omega\psi$ ($D_0$ is a core for the closure). For every finite set $F$ of bonds, $\sum_{b\in F}\|\pi(P_b)\xi_n\|^2\le\langle\xi_n,H_0\xi_n\rangle$; letting $n\to\infty$ gives $\sum_{b\in F}\|\pi(P_b)\psi\|^2\le\langle\psi,H_\omega\psi\rangle$, and so $\sum_b\|\pi(P_b)\psi\|^2\le\langle\psi,H_\omega\psi\rangle$.

\emph{The kernel.} Let $H_\omega\psi=0$ and $\|\psi\|=1$. By the inequality, the vector state $\omega_\psi=\langle\psi,\pi(\cdot)\psi\rangle$ is FF, so $\omega_\psi=\omega$. Then $U\pi(A)\Omega:=\pi(A)\psi$ is well defined and isometric, since $\|\pi(A)\psi\|^2=\omega(A^*A)=\|\pi(A)\Omega\|^2$, and it extends to an isometry of $\cH$ with $U\pi(B)=\pi(B)U$ for all $B\in\cA$. Taking adjoints, $U^*$ also commutes with $\pi(\cA)$, so $U\in\pi(\cA)'=\C\id$ by irreducibility. Hence $\psi=U\Omega\in\C\Omega$. Conversely $H_\omega\Omega=0$, since $\delta(\id)=0$.
\end{proof}

This is the argument sketched in \cite[Sect.~5.5]{P7}. It uses no spectral bound.

\section{(R): from frustration-free states to pinned classical measures}\label{sec:R}

\subsection{Finite trees and pinned measures}
For a finite subtree $\Lambda$ of $T_3$ (a nonempty connected vertex set) let $I(\Lambda)$ be the sites with both endpoints in $\Lambda$ (\emph{interior}) and $\partial\Lambda$ the sites with exactly one endpoint in $\Lambda$ (\emph{pinned}). At a vertex $v$ write $w_v(n)=\prod_{\{x,y\}\subset T(v)}(1-n_x\cdot n_y)$. For $\eta\in(\Sph)^{\partial\Lambda}$ let $w_v^\eta$ be $w_v$ with the pinned sites set to $\eta$ and with the factor $(1-\eta_f\cdot\eta_g)$ \emph{omitted} for every pair of pinned sites $f,g\in T(v)$. Put
\[
Z_\Lambda(\eta)=\int\prod_{v\in\Lambda}w_v^\eta\;dn_{I(\Lambda)},\qquad
\mu^\eta_\Lambda(f)=\frac1{Z_\Lambda(\eta)}\int f\prod_{v\in\Lambda}w_v^\eta\;dn_{I(\Lambda)} .
\]
Here $Z_\Lambda(\eta)>0$ for every $\eta$. Each factor $1-n_x\cdot n_y$ or $1-n_x\cdot\eta_y$ that remains involves at least one interior spin. As a function of the interior spins it vanishes only on a closed set with empty interior, so the product is positive on a dense open set. (JNY prove the same positivity in \cite[proof of Lemma~2.2]{JNY26}.)

\subsection{The reduction}
Fix a root vertex $o$, write $B_R=\{v:d_{T_3}(o,v)\le R\}$ and $S_R$ for the sphere of radius $R$. For $R\ge1$, $I(B_R)$ consists of the sites with both endpoints in $B_R$, and $\partial B_R$ consists of the $3\cdot2^R$ sites joining $S_R$ to $S_{R+1}$ \chk{C6.1}. Let $\Lambda_R$ be the subgraph of $L(T_3)$ with site set $X_R=I(B_R)\cup\partial B_R$ whose bonds are the bonds of the triangles $T(v)$, $v\in B_R$, \emph{except} the bond between the two pinned sites at each $v\in S_R$. In $\Lambda_R$ every interior site has degree~4 and every pinned site has degree~1.

\begin{proposition}[reduction]\label{prop:R}
Let $\omega$ be an FF state and $R\ge1$. There is a probability measure $\nu_R$ on $(\Sph)^{\partial B_R}$, depending on $\omega$, such that for every $A\in\cA_{I(B_R)}$ and every symbol $a_A$,
\[
\omega(A)=\int\nu_R(d\eta)\;\mu^\eta_{B_R}(a_A).
\]
\end{proposition}

\begin{proof}
Let $\rho$ be the density matrix of $\omega$ on $\cA_{X_R}$ and $E$ the bond set of $\Lambda_R$. For $b\in E$, $\tr(\rho P_b)=\|P_b\rho^{1/2}\|_2^2=0$, so $P_b\rho=0$ and $\operatorname{ran}\rho\subset\ker H_E$. Since every site has degree at most~4 in $E$, \cite[Lemma~2.1]{P7} (equivalently \cite[Thm.~2.1]{JNY26}, from \cite{KLT88}) gives $\ker H_E=\{\Psi(f)=(\prod_{b\in E}\omega_b)f\}$, with $f$ a polynomial of degree $3$ in each pinned site and $0$ in each interior site. Write $\rho=\sum_i\lambda_i|\Psi(f_i)\rangle\langle\Psi(f_i)|$.

By Lemma~\ref{lem:symbol}(i),(iv), for each $i$
\begin{align*}
\langle\Psi(f_i),A\Psi(f_i)\rangle&=\int a_A(n)\,|\Psi(f_i)(\zeta(n))|^2\,dn\\
&=\int a_A(n)\,2^{-|E|}\!\!\prod_{\{x,y\}\in E}\!(1-n_x\cdot n_y)\;|f_i(\zeta(n_{\partial B_R}))|^2\,dn .
\end{align*}
The product over $E$ equals $\prod_{v\in B_R}w_v^\eta$ with $\eta=n_{\partial B_R}$, because the removed bonds are exactly the omitted pinned--pinned factors. The factor $|f_i|^2$ depends only on the pinned spins, and $a_A$ only on interior spins. Integrating the interior spins first (Fubini) gives
\[
\langle\Psi(f_i),A\Psi(f_i)\rangle=2^{-|E|}\int d\eta\;|f_i(\zeta(\eta))|^2\,Z_{B_R}(\eta)\,\mu^\eta_{B_R}(a_A).
\]
Sum with the weights $\lambda_i$ and put $\nu_R(d\eta)=2^{-|E|}\sum_i\lambda_i|f_i(\zeta(\eta))|^2Z_{B_R}(\eta)\,d\eta$. Then $\nu_R\ge0$, and taking $A=\id$ shows that its total mass is $\omega(\id)=1$.

This is \cite[Lemma~2.2]{JNY26} (the ``bulk-boundary map'') for $\Gamma=L(T_3)$, $\Lambda=\Lambda_R$ and $\Lambda'=\operatorname{supp}A$, and its hypotheses hold. (i) $\Lambda'\subset\mathring\Lambda_R$: in JNY's sense the interior of $\Lambda_R$ consists of the sites whose degree in $\Lambda_R$ equals their degree in $\Gamma$, namely $I(B_R)$. (ii) No bond of $E$ joins two boundary sites. That is why $\Lambda_R$ is not the induced subgraph: in the induced subgraph, hypothesis~(ii) fails at every vertex of $S_R$. Our $\mu^\eta_{B_R}(a_A)$ is their $\omega_\Lambda(A;\eta)$.
\end{proof}

What \cite{JNY26} does not cover, and is proved here, is the following: the passage from an arbitrary FF state of the infinite system to a mixture of their $\Psi(f)$; the choice of volumes on the cactus that satisfies their hypothesis~(ii); the symbol calculus in the form used below (Lemma~\ref{lem:symbol}, in particular the symbol $3n$ of $S$); and everything from here on. The proof above does not depend on their lemma; it is included so that a reader can check the match.

\section{The classical model on the tree}\label{sec:classical}

\begin{definition}[free measure]\label{def:free}
For a finite subtree $H$ let $X(H)=I(H)\cup\partial H$ be the sites with an endpoint in $H$, and let $\mu_H(dn)=(9/8)^{|V(H)|}\prod_{v\in H}w_v(n)\,dn_{X(H)}$.
\end{definition}

\begin{lemma}\label{lem:free}
$\int\!\!\int w(n,y,z)\,dy\,dz=8/9$ for every $n$. Hence each $\mu_H$ is a probability measure, and the marginal of $\mu_{H'}$ on $X(H)$ is $\mu_H$ whenever $H\subset H'$. There is a unique probability measure $\mu$ on $(\Sph)^\Sigma$ whose marginal on $X(H)$ is $\mu_H$ for every finite subtree $H$. If $\Lambda\subset H'$ are finite subtrees with $X(\Lambda)\subset X(H')$, then under $\mu_{H'}$ the conditional law of the spins in $I(\Lambda)$, given the other spins of $X(H')$, is $\mu^\eta_\Lambda$, with $\eta$ the spins of $\partial\Lambda$.
\end{lemma}

\begin{proof}
The double integral is rotation invariant in $n$, so it is constant; its mean over $n$ is $W_{000}=8/9$ \chk{C1.1}. Grow $H'$ from $H$ one vertex $c$ at a time: the site joining $c$ to the current tree is already present, and integrating the two new sites of $T(c)$ out of $w_c$ gives $8/9$. Kolmogorov's extension theorem gives $\mu$. For the conditional law: in $\mu_{H'}$ the spins of $I(\Lambda)$ occur only in $w_v$, $v\in\Lambda$. Given the other spins, these factors equal $\prod_{v\in\Lambda}w^\eta_v$ times the omitted factors $1-\eta_f\cdot\eta_g$, which do not involve $I(\Lambda)$ and are nonzero $\mu$-almost surely.
\end{proof}

\subsection{Messages}
Let $\Lambda\supset H$ be finite subtrees with $X(H)\subset I(\Lambda)$, and let $C(H)=\partial H$ be the cut sites of $H$; then $|C(H)|=|V(H)|+2$ \chk{C6.1}. For $x\in C(H)$ let $c_x\notin H$ be its outer endpoint and $\Lambda_x$ the vertices of $\Lambda$ on $c_x$'s side of $x$. The \emph{message} of $x$ is
\[
m_x(n)=\int\prod_{v\in\Lambda_x}w^\eta_v\;dn_{I(\Lambda)\cap X(\Lambda_x)\setminus\{x\}}\qquad(n_x=n).
\]
If $c_x$ has child sites $y,z$ (its other two sites), then
\begin{equation}\label{eq:rec}
m_x(n)=\int\!\!\int w(n,n_y,n_z)\,m_y(n_y)\,m_z(n_z)\,dn_y\,dn_z,
\end{equation}
where a pinned child contributes the evaluation at $\eta$ in place of an integral against a message. At a vertex whose two child sites are both pinned, $m_x(n)=(1-n\cdot\eta_y)(1-n\cdot\eta_z)$, a \emph{leaf pair}. By induction, every message is a nonnegative polynomial of degree at most~2 in $n$ with positive mean. We write $\hat m=m/\!\int m\,dn$ and, on the sphere,
\begin{gather*}
\hat m(n)=1+p\cdot n+n^{\mathsf T}An\quad(A=A^{\mathsf T},\ \tr A=0),\\
N(\hat m)^2:=\|\hat m-1\|^2_{L^2(dn)}=\tfrac13|p|^2+\tfrac2{15}\tr A^2\ \chk{C1.8}.
\end{gather*}
In channel coordinates $u=p/\sqrt3$ (the $l=1$ part) and $|Q_A|^2=\frac2{15}\tr A^2$ (the $l=2$ part), $N^2=|u|^2+|Q_A|^2$. The \emph{depth} of $x$ is the number of triangles from $c_x$ down to the pinned sites. If $\Lambda=\Lambda_k(H):=\{v:d(v,H)\le k-1\}$, every cut site of $H$ has depth $k-1$, and every leaf of its branch is a leaf pair.

\begin{lemma}[localization]\label{lem:loc}
For bounded measurable $f$ on $(\Sph)^{X(H)}$,
\begin{gather*}
\mu^\eta_\Lambda(f)=\frac{\int f\prod_{v\in H}w_v\prod_{x\in C(H)}\hat m_x(n_x)\,dn}{\int\prod_{v\in H}w_v\prod_{x\in C(H)}\hat m_x(n_x)\,dn},\\
\mu(f)=\mu_H(f)=\text{the same with all }\hat m_x\equiv1 .
\end{gather*}
\end{lemma}

\begin{proof}
Fubini: integrate the interior spins on the far side of each cut site first. The second statement is Definition~\ref{def:free}.
\end{proof}

\subsection{The channel decomposition at a triangle}
Let $Y_0=1$, $Y_{1i}=\sqrt3\,n_i$, and $Y_{2,xy}=\sqrt{15}\,xy$, $Y_{2,yz}$, $Y_{2,xz}$, $Y_{2,x^2-y^2}=\frac{\sqrt{15}}2(x^2-y^2)$, $Y_{2,z^2}=\frac{\sqrt5}2(3z^2-1)$ be the real harmonics of degree $\le2$, orthonormal for $dn$. Since $w$ has degree at most~2 in each spin, $w=\frac89\sum_{c_1,c_2,c_3}t_{c_1c_2c_3}Y_{c_1}(n)Y_{c_2}(y)Y_{c_3}(z)$, and by \eqref{eq:rec} the channel coefficients of the messages obey $m_x[c_1]=\frac89\sum t_{c_1c_2c_3}m_y[c_2]m_z[c_3]$. The tensor $t$ is symmetric under permutations of its three slots.

\begin{proposition}[channels]\label{prop:channels}
(i) $W_{000}=\int\!\int\!\int w=8/9$, so $t_{000}=1$. (ii) \emph{One-leg components vanish}: $t_{c00}=t_{0c0}=t_{00c}=0$ for $c\ne0$. (iii) \emph{Transfer factors}: $t_{1i,1j,0}=-\frac14\delta_{ij}$ and $t_{2i,2j,0}=-\frac1{20}\delta_{ij}$. (iv) The nonzero blocks $(l_1,l_2,l_3)$ are exactly $(000)$ and the permutations of $(011)$, $(022)$ and $(112)$, together with $(222)$. (v) Their squared Frobenius norms are $\|t_{011}\|^2=\frac3{16}$, $\|t_{022}\|^2=\frac1{80}$, $\|t_{112}\|^2=\frac3{32}$ and $\|t_{222}\|^2=\frac7{800}$. For example, $t_{1x,1y,2xy}=\frac{\sqrt{15}}{40}$ and $t_{2xy,2yz,2xz}=-\frac{\sqrt{15}}{200}$.
\end{proposition}

\begin{proof}
(i), (ii): Lemma~\ref{lem:free}. (iii): $\int w\,dz=h(n\cdot y)$ with $h(t)=(1-t)(1+t/3)$. By the Funk--Hecke formula $\int h(n\cdot y)Y_l(y)\,dy=\lambda_lY_l(n)$ with $\lambda_l=\frac12\int_{-1}^1h(t)P_l(t)\,dt$. This gives $\lambda_0=\frac89$, $\lambda_1=-\frac29$, $\lambda_2=-\frac2{45}$ and $\lambda_l=0$ for $l\ge3$ \chk{C1.2, C5.5}, and the ratios $-\frac14,-\frac1{20}$. For $l=1$ no formula is needed: $\int h(n\cdot y)\,y\,dy$ is a rotation-equivariant vector, hence $c\,n$ with $c=\frac12\int h(t)t\,dt$. (iv) $w$ is invariant under $(n,y,z)\mapsto(-n,-y,-z)$ and $Y_l(-n)=(-1)^lY_l(n)$, so $l_1+l_2+l_3$ is even. The blocks $(0,l,l')$ with $l\neq l'$ vanish because $\int w\,dn=h(y\cdot z)$ is diagonal in $l$. The remaining even blocks are the listed ones and the one-leg blocks $(002)$, which vanish by (ii). The listed blocks are nonzero by (v). (v): exact computation of all $729$ entries \chk{C1.4--C1.6}.
\end{proof}

\begin{lemma}[the recursion; cf.\ \cite{Memo}]\label{lem:step}
If $\hat m_y=1+p\cdot n+n^{\mathsf T}An$ and $\hat m_z=1+q\cdot n+n^{\mathsf T}Bn$, then $\hat m_x=1+p'\cdot n+n^{\mathsf T}A'n$ with
\begin{align*}
D&=1-\tfrac1{12}\,p\cdot q-\tfrac1{150}\tr(AB),\\
p'D&=-\tfrac14(p+q)+\tfrac1{20}(Bp+Aq),\\
A'D&=-\tfrac1{20}(A+B)+\tfrac18\big(\sym(qp^{\mathsf T})-\tfrac13(p\cdot q)\id\big)-\tfrac1{50}\big(\sym(AB)-\tfrac13\tr(AB)\id\big),
\end{align*}
where $\sym(X)=\frac12(X+X^{\mathsf T})$ and $D=\frac98\int\!\!\int\!\!\int w(n,y,z)\,\hat m_y(y)\,\hat m_z(z)\,dn\,dy\,dz>0$. In terms of the messages of~\eqref{eq:rec}, $D=\frac98\int m_x\,dn\big/\big(\int m_y\,dn\int m_z\,dn\big)$.
\end{lemma}

\begin{proof}
Use $\int y_i\,dy=0$, $\int y_iy_j\,dy=\frac13\delta_{ij}$, $\int y_iy_jy_k\,dy=0$ and $\int y_iy_jy_ky_l\,dy=\frac1{15}(\delta_{ij}\delta_{kl}+\delta_{ik}\delta_{jl}+\delta_{il}\delta_{jk})$. Then $\int\hat m_z=1$, $\int z\,\hat m_z=q/3$ and $\int zz^{\mathsf T}\hat m_z=\frac13\id+\frac2{15}B$, so
\[
\int(1-n\cdot z)(1-y\cdot z)\hat m_z(z)\,dz=\alpha+L\cdot y,\qquad \alpha=1-\tfrac13n\cdot q,\quad L=\tfrac13(n-q)+\tfrac2{15}Bn .
\]
Integrating $(1-n\cdot y)(\alpha+L\cdot y)$ against $\hat m_y$ in the same way gives
\[
\int\!\!\int w\,\hat m_y\hat m_z=\alpha+\tfrac13(L-\alpha n)\cdot p-\tfrac13 n\cdot L-\tfrac2{15}n^{\mathsf T}AL .
\]
Expanding, and using $|n|=1$ and $n^{\mathsf T}Cn=\frac13\tr C+n^{\mathsf T}(\sym C-\frac13\tr C\,\id)n$, the constant term is $\frac89-\frac2{27}p\cdot q-\frac4{675}\tr(AB)=\frac89D$. The linear term is $\frac89p'D$ and the traceless quadratic term is $\frac89A'D$. The full symbolic identity, in all 16 free parameters, is checked exactly \chk{C1.7}. With $q=0$, $B=0$ the map is $p'=-p/4$, $A'=-A/20$, which recovers Proposition~\ref{prop:channels}(iii).
\end{proof}

\section{The contraction}\label{sec:contract}

\begin{lemma}[norm bounds]\label{lem:norms}
With $a=|u_y|$, $c=|Q_A|$, $b=|u_z|$, $d=|Q_B|$:
\begin{gather*}
|u'|\,D\le\tfrac14(a+b)+\tfrac{\sqrt5}{20}(ad+bc),\qquad
|Q_{A'}|\,D\le\tfrac1{20}(c+d)+\tfrac{\sqrt5}{20}ab+\tfrac{\sqrt5}{50}cd,\\
D\ge1-\tfrac14ab-\tfrac1{20}cd .
\end{gather*}
\end{lemma}

\begin{proof}
Three facts are used. (1) For traceless symmetric $B$ with eigenvalues $\lambda_1+\lambda_2+\lambda_3=0$, $\sum\lambda_i^2-\frac32\lambda_1^2=\frac12(\lambda_2-\lambda_3)^2$, so $\|B\|_{\rm op}\le\sqrt{2/3}\,\|B\|_F$ \chk{C2.1}. (2) $\|\sym(qp^{\mathsf T})-\frac13(p\cdot q)\id\|_F^2=\frac12|p|^2|q|^2+\frac16(p\cdot q)^2\le\frac23|p|^2|q|^2$ \chk{C2.2}. (3) $\|\sym(AB)-\frac13\tr(AB)\id\|_F\le\|AB\|_F\le\|A\|_{\rm op}\|B\|_F$, since symmetrizing and removing the trace are orthogonal projections. With $|p|=\sqrt3|u|$ and $\|A\|_F=\sqrt{15/2}\,|Q_A|$, each term of Lemma~\ref{lem:step} is bounded by the stated multiple. For example, $|Bp|/(20\sqrt3)\le\sqrt{2/3}\sqrt{15/2}\,|Q_B||u_y|/20=\frac{\sqrt5}{20}da$. The five coefficients $\frac{\sqrt5}{20},\frac{\sqrt5}{20},\frac{\sqrt5}{50},\frac14,\frac1{20}$ are recomputed exactly in \chk{C2.3}, and the three inequalities are spot-checked on random exact inputs in \chk{C2.5}.
\end{proof}

\begin{lemma}[leaf pairs]\label{lem:leaf}
For unit vectors $a,b$ with $s=a\cdot b$, the normalized leaf pair $\hat m=(1-n\cdot a)(1-n\cdot b)/(1+s/3)$ has
\[
N(\hat m)^2=\frac{s^2+30s+33}{5(s+3)^2}=\frac45-\frac{3(s-1)^2}{5(s+3)^2}\le\frac45 .
\]
\end{lemma}

\begin{proof}
$\int(1-n\cdot a)(1-n\cdot b)\,dn=1+s/3$ \chk{C3.1}, $p=-(a+b)/(1+s/3)$ and $A=(\sym(ab^{\mathsf T})-\frac s3\id)/(1+s/3)$. Then $|p|^2=(2+2s)/(1+s/3)^2$ and $\tr A^2=(\frac12+\frac{s^2}6)/(1+s/3)^2$ \chk{C3.2--C3.4}.
\end{proof}

\begin{remark}
The bound $\sqrt{4/5}$ holds for \emph{every} message, not only for leaf pairs. In \eqref{eq:rec}, $\hat m_x$ is an average of the normalized leaf pairs $(1-n\cdot y)(1-n\cdot z)/(1+y\cdot z/3)$ with the nonnegative weights $\propto(1+y\cdot z/3)(1-y\cdot z)m_y(y)m_z(z)$ \chk{C3.5}, and $N$ is convex. The proof below does not need this.
\end{remark}

\begin{lemma}[contraction]\label{lem:contract}
If $N(\hat m_y),N(\hat m_z)\le M\le\sqrt{4/5}$, then $N(\hat m_x)\le\rho M$, where one may take (i) $\rho=\frac{37}{38}$ or (ii) $\rho=0.675$.
\end{lemma}

\begin{proof}
(i) Set $a,b,c,d\le M$ in Lemma~\ref{lem:norms}. This gives $N(\hat m_x)\le R(M)M$ with
\[
R(M)=\frac{\sqrt{(\frac12+\frac{\sqrt5}{10}M)^2+(\frac1{10}+\frac{7\sqrt5}{100}M)^2}}{1-\frac3{10}M^2},
\]
which is increasing on $[0,\sqrt{4/5}]$. At $M=2/\sqrt5$ we have $\sqrt5M=2$, the numerator is $\sqrt{0.49+0.0576}=0.74$ and the denominator is $0.76$, so $R=\frac{37}{38}<1$ \chk{C4.1}. (ii) Use $a^2+c^2\le M^2$ and $b^2+d^2\le M^2$. The bound of Lemma~\ref{lem:norms} is increasing in each of $a,b,c,d$, and increasing in $M$ at fixed $(a,b,c,d)/M$, so it suffices to take $M^2=\frac45$ and points on the two circles. Write $a=M\alpha$, $c=M\gamma$, $b=M\beta$, $d=M\delta$, with $\alpha,\beta\in[0,1]$, $\gamma=\sqrt{1-\alpha^2}$ and $\delta=\sqrt{1-\beta^2}$. At $M^2=\frac45$ (so that $\sqrt5M=2$) the bound of Lemma~\ref{lem:norms} on $N(\hat m_x)/M$ becomes $G=\sqrt{U^2+V^2}/W$ with
\[
U=\tfrac{\alpha+\beta}4+\tfrac{\alpha\delta+\beta\gamma}{10},\qquad V=\tfrac{\gamma+\delta}{20}+\tfrac{\alpha\beta}{10}+\tfrac{\gamma\delta}{25},\qquad W=1-\tfrac{\alpha\beta}5-\tfrac{\gamma\delta}{25},
\]
which has rational coefficients, $W\ge\frac{19}{25}$, and is increasing in each of $\alpha,\beta,\gamma,\delta\ge0$. The branch-and-bound starts from the $256$ squares of side $\frac1{16}$ that tile $[0,1]^2$ in the variables $(\alpha,\beta)$. On a square $[\alpha_0,\alpha_1]\times[\beta_0,\beta_1]$ the points of the arcs have $\alpha\le\alpha_1$, $\beta\le\beta_1$, $\gamma\le\sqrt{1-\alpha_0^2}$ and $\delta\le\sqrt{1-\beta_0^2}$, so $G\le G(\alpha_1,\beta_1,\bar\gamma,\bar\delta)$, where $\bar\gamma=(\lfloor2^{24}\sqrt{1-\alpha_0^2}\rfloor+1)/2^{24}$ is the least multiple of $2^{-24}$ above $\sqrt{1-\alpha_0^2}$ (computed with an integer square root), and likewise $\bar\delta$. This bound is evaluated exactly in rationals, squared, and compared with $0.675^2$; a square on which it is larger is split into its four quarters. After eight rounds no square is left to split; $4168$ squares were examined in all. The squares that were not split tile $[0,1]^2$, so $G\le0.675$ on the arcs. At the grid point $\alpha=\beta=0.965$, with lower bounds for the square roots, $G\ge0.67437$ \chk{C4.2}.
\end{proof}

\begin{corollary}\label{cor:depth}
In a branch whose leaves are all leaf pairs at the same depth (as in every volume used below), a message of depth $j\ge1$ has $N(\hat m)\le M_j:=\sqrt{4/5}\,\rho^{\,j-1}$, for both values of $\rho$.
\end{corollary}

\begin{proof}
Depth~1 is Lemma~\ref{lem:leaf}. At depth $j+1$, both children have depth $j$ (uniform-depth volumes), so Lemma~\ref{lem:contract} applies with $M=M_j\le\sqrt{4/5}$.
\end{proof}

Exact messages from random rational pins and from all-equal pins obey this bound, and the ratios for all-equal pins approach $\frac12$ \chk{C4.3}. Moreover, the disc bound $R_{\rm disc}(M)$ of Lemma~\ref{lem:contract}(ii) tends, as $M\to0$, to $\sup\sqrt{(\alpha+\beta)^2/16+(\gamma+\delta)^2/400}=\frac12$ over $\alpha^2+\gamma^2\le1$, $\beta^2+\delta^2\le1$. So the sequence $M'_1=\sqrt{4/5}$, $M'_{j+1}=R_{\rm disc}(M'_j)M'_j$, which also bounds messages of depth $j$, satisfies $M'_{j+1}/M'_j\to\frac12$.

\begin{lemma}[from messages to expectations]\label{lem:exp}
For a polynomial $g$ of degree $\le2$ on $\Sph$ with mean $1$, $\|g-1\|_\infty\le\sqrt8\,N(g)$ \chk{C2.4}. Consequently, if $N(\hat m_x)\le M$ for all $x\in C(H)$ and $\varepsilon=(1+\sqrt8M)^{|C(H)|}-1<1$, then for bounded $f$ on $(\Sph)^{X(H)}$
\[
|\mu^\eta_\Lambda(f)-\mu(f)|\le2\|f\|_\infty\frac{\varepsilon}{1-\varepsilon}.
\]
\end{lemma}

\begin{proof}
Cauchy--Schwarz and the addition theorem $\sum_{m}Y_{lm}(n)^2=2l+1$ give $|g(n)-1|\le N(g)\sqrt{3+5}$. Write $\prod_{x\in C(H)}\hat m_x=1+\Delta$, so that $|\Delta|\le\varepsilon$. By Lemma~\ref{lem:loc}, with $E_0=\mu_H$,
\[
\mu^\eta_\Lambda(f)-\mu(f)=\frac{E_0[f\Delta]-E_0[f]E_0[\Delta]}{1+E_0[\Delta]},
\]
whose modulus is at most $2\|f\|_\infty\varepsilon/(1-\varepsilon)$.
\end{proof}

\section{Proofs of Theorem~\ref{thm:main}(a)--(d)}\label{sec:proofs}

\paragraph{(a) Uniqueness} Frustration-free states exist by \cite[Thm.~D(a)]{P7}, since $T_3\in\mathcal G$; that part of Theorem~D uses only \cite[Lemma~2.1]{P7} and compactness. Let $\omega$ be FF and let $A$ be local, with $\operatorname{supp}A\subset X(B_r)$. For $R>r$ we have $X(B_r)\subset I(B_R)$ and $B_R=\Lambda_{R-r+1}(B_r)$, so the cut sites of $B_r$, numbering $|C(B_r)|=3\cdot2^r$, have depth $R-r$. Proposition~\ref{prop:R}, Corollary~\ref{cor:depth} and Lemma~\ref{lem:exp} give
\begin{gather*}
|\omega(A)-\mu(a_A)|\le\sup_\eta|\mu^\eta_{B_R}(a_A)-\mu(a_A)|\le2\|a_A\|_\infty\frac{\varepsilon_R}{1-\varepsilon_R},\\
\varepsilon_R=\big(1+\sqrt8M_{R-r}\big)^{3\cdot2^r}-1\to0 .
\end{gather*}
Here $M_{R-r}\to0$ already with the hand-derived factor $\rho=\frac{37}{38}$ of Lemma~\ref{lem:contract}(i); the branch-and-bound behind (ii) (check C4.2) only sharpens the rate in (d). So $\omega(A)=\mu(a_A)$ for every local $A$, and by continuity $\omega$ is determined. Any two FF states therefore coincide. (The value $\mu(a_A)$ does not depend on the choice of symbol, since it equals $\omega(A)$.)

\paragraph{(b)} It follows from (a) and Proposition~\ref{prop:S}.

\paragraph{(c) The correlation formula} Let $d=d(x,y)\ge1$. Let $x=x_0,x_1,\dots,x_d=y$ be the path of sites, with $x_{i-1},x_i\in T(v_i)$, and let $f_i$ be the third site of $T(v_i)$. Take $H=\{v_1,\dots,v_d\}$, so that $X(H)=\{x_0,\dots,x_d,f_1,\dots,f_d\}$. By Lemma~\ref{lem:symbol}(iii) and (a), $\omega_*(S^a_xS^b_y)=9\,\mu_H(n^a_{x_0}n^b_{x_d})$. Integrating out each $f_i$ from $w_{v_i}$ gives $h(n_{x_{i-1}}\cdot n_{x_i})$, so $(n_{x_0},\dots,n_{x_d})$ is a Markov chain with uniform marginals and kernel $\frac98h(n\cdot n')\,dn'$. By Proposition~\ref{prop:channels}(iii), $\int\frac98h(n\cdot n')\,n'\,dn'=-\frac14n$. Hence $E[n^b_{x_d}\mid n_{x_0}]=(-\frac14)^dn^b_{x_0}$, and $\mu_H(n^a_{x_0}n^b_{x_d})=(-\frac14)^d\cdot\frac13\delta_{ab}$. Thus $\omega_*(S^a_xS^b_y)=3\delta_{ab}(-\frac14)^d$ and $\omega_*(S_x\cdot S_y)=9(-\frac14)^d$. The correlation length is $1/\ln4\approx0.7213$ triangles \chk{C6.3}. (For $x=y$, $\omega_*(S_x\cdot S_x)=6$; the formula is for distinct sites.)

\emph{Independent checks.} (1) Brute-force exact integration over all $2d+1$ spins, side spins included, gives $\mu_H(n_{x_0}\cdot n_{x_d})=(-\frac14)^d$ for $d=1,\dots,4$ \chk{C5.5}. (2) A quantum computation that does not use symbols: the AKLT state on a chain of $d$ triangles is built as a tensor network, with spin-1 legs, the $\varepsilon$ tensor on each triangle and the projection onto spin~2 at each site, and with every dangling leg traced out. In the classical picture this is boundary weight $F\equiv$ const, hence the free measure. Exact rational contraction gives $\langle S_x\cdot S_y\rangle=9(-\frac14)^d$ for $d=1,\dots,8$, and $\langle S_x\cdot S_x\rangle=6$ \chk{C5.6}.

\paragraph{(d) Decay} The symbol of $AB$ is $a_Aa_B$ (Lemma~\ref{lem:symbol}(i); $X(H)$ and $Z$ are disjoint, since sites of $X(H)$ have both endpoints within distance~1 of $H$). Let $\Lambda=\Lambda_k(H)$ and choose a finite subtree $H'$ with $X(\Lambda)\cup Z\subset X(H')$. No site of $Z$ is interior to $\Lambda$, so $a_B$ is a function of the spins of $X(H')\setminus I(\Lambda)$. By Lemma~\ref{lem:free}, the conditional expectation of $a_A$ under $\mu_{H'}$ given those spins is $\mu^\eta_\Lambda(a_A)$, and $\mu_{H'}$ is the marginal of $\mu$. Hence
\[
|\omega_*(AB)-\omega_*(A)\omega_*(B)|=\big|E_\mu\big[(\mu^\eta_\Lambda(a_A)-\mu(a_A))\,a_B\big]\big|\le\|a_B\|_\infty\sup_\eta|\mu^\eta_\Lambda(a_A)-\mu(a_A)| .
\]
The cut sites of $H$ have depth $k-1$, so $M_{k-1}=\sqrt{4/5}\,\rho^{k-2}$, and $\sqrt8M_{k-1}=\sqrt{32/5}\,\rho^{k-2}$. Lemma~\ref{lem:exp} with $|C(H)|=|V(H)|+2$ finishes the proof. By Lemma~\ref{lem:symbol}(ii) the right side is at most $C_{X(H)}C_Z\|A\|\|B\|\cdot O(\rho^{k})$ as $k\to\infty$.

\section{Consequences with Theorem D}\label{sec:D}

\paragraph{Spectrum} $T_3\in\mathcal G$, so \cite[Thm.~D(b)]{P7} gives $\spec H_{\omega_*}\subset\{0\}\cup[\Dstar,\infty)$. With (b), $0$ is a simple isolated eigenvalue.

\begin{lemma}[$H_\omega$ implements the dynamics]\label{lem:dyn}
For finite $\Lambda\uparrow\Sigma$ and every $t\in\R$, $\tau^\Lambda_t(A)=e^{itH_\Lambda}Ae^{-itH_\Lambda}$ converges in norm to an automorphism $\tau_t(A)$, with $\tau_t(A)=\sum_n(it)^n\delta^n(A)/n!$ for local $A$ and $|t|<1/8$. For every FF state $\omega$, $e^{itH_\omega}\pi(A)e^{-itH_\omega}=\pi(\tau_t(A))$ for all $t$ and $A\in\cA$.
\end{lemma}

\begin{proof}
The counting of \cite[Thm.~D, Step~5]{P7} applies to $\mathrm{ad}_{H_\Lambda}$ uniformly in $\Lambda$: $\|\mathrm{ad}^n_{H_\Lambda}(A)\|\le\|A\|8^n(s+n-1)!/(s-1)!$ with $s=|\operatorname{supp}A|$. Moreover $\mathrm{ad}^n_{H_\Lambda}(A)=\delta^n(A)$ once $\Lambda$ contains all sites within distance $n$ of $\operatorname{supp}A$. So for $|t|<1/8$ the power series converge and $\tau^\Lambda_t(A)\to\sum(it)^n\delta^n(A)/n!$. The maps $\tau^\Lambda_t$ are isometric, so the convergence extends to $\cA$, and the limit is an isometric $*$-endomorphism, inverted by $\tau_{-t}$. For general $t$ write $\tau^\Lambda_t=(\tau^\Lambda_{t/m})^m$; products of strongly convergent contractions converge strongly. By \cite[Thm.~D, Step~5]{P7}, the vectors of $D_0$ are analytic for $H_\omega$, with $\sum_n\frac{|t|^n}{n!}\|H_\omega^n\pi(A)\Omega\|<\infty$ for $|t|<\frac18$. So $e^{itH_\omega}\pi(A)\Omega=\sum(it)^n\pi(\delta^n(A))\Omega/n!=\pi(\tau_t(A))\Omega$. Then $e^{itH_\omega}\pi(B)\pi(A)\Omega=\pi(\tau_t(B))e^{itH_\omega}\pi(A)\Omega$ on the dense set $D_0$, so $e^{itH_\omega}\pi(B)e^{-itH_\omega}=\pi(\tau_t(B))$ for $|t|<\frac18$, and for all $t$ by the group property.
\end{proof}

\paragraph{Exponential clustering (Theorem~\ref{thm:main}(e))} The Nachtergaele--Sims theorem \cite[Thm.~2 and eq.~(13)]{NS06} applies to a representation with $\pi(\tau_t(A))=e^{itH}\pi(A)e^{-itH}$, $H\ge0$, $H\Omega=0$ and a gap; here these hold by Lemma~\ref{lem:dyn} and the spectrum statement. Its interaction norm \cite[eq.~(1)]{NS06} is $\|\Phi\|_\lambda=\sup_x\sum_{X\ni x}|X|\,\|\Phi(X)\|\,N^{2|X|}e^{\lambda D(X)}=4\cdot2\cdot1\cdot5^4e^\lambda=5000\,e^\lambda$, finite on the cactus. Their Lieb--Robinson bound \cite[Thm.~1]{NS06} needs no growth condition on the graph. The Lieb--Robinson bound passes to the infinite system because $\tau^\Lambda_t\to\tau_t$ (Lemma~\ref{lem:dyn}) and the constants do not depend on $\Lambda$. Apply \cite[Thm.~2]{NS06} to $A\in\cA_{\{x\}}$ and $B-\omega_*(B)$, which has norm at most $2\|B\|$ and satisfies $P_0(B-\omega_*(B))\Omega=P_0(B-\omega_*(B))^*\Omega=0$ because $\ker H=\C\Omega$; at $b=0$ their bound \cite[eq.~(10)]{NS06}, with the constant $c(A,B')$ of \cite[eq.~(11)]{NS06}, reads, for $B'=B-\omega_*(B)\in\cA_Y$, whose correlation $\langle\Omega,\pi(A)\pi(B')\Omega\rangle$ with $A$ is $\omega_*(AB)-\omega_*(A)\omega_*(B)$,
\[
|\omega_*(AB)-\omega_*(A)\omega_*(B)|\le\|A\|\,\|B'\|\Big(1+\frac{2|Y|}{\pi}+\frac{1}{\sqrt{\pi\mu\,d(x,Y)}}\Big)e^{-\mu\,d(x,Y)},
\]
and $\|B'\|\le2\|B\|$ gives the inequality of Theorem~\ref{thm:main}(e). Use $\gamma=\Dstar$ (any $\gamma'$ below the true gap is admissible in their proof) and $\mu=\gamma\lambda/(4\|\Phi\|_\lambda+\gamma)$ \cite[eq.~(12)]{NS06}. With the exact value $\Dstar=11(2-\sqrt3)(59-3\sqrt{313})/3360\in[0.0051971299,0.0051971300]$, $\mu$ at $\lambda=1$ is at least $9.55\cdot10^{-8}$ (this needs $\Dstar\ge20000e\cdot r/(1-r)\approx0.0051919188$ for $r=9.55\cdot10^{-8}$). The maximum over $\lambda$ is attained within $10^{-6}$ of $\lambda=1$ and lies in $[9.55,9.57]\cdot10^{-8}$ \chk{C6.2}. This exponent is about $4\cdot10^6$ times smaller than the per-triangle exponent $\ln(1/0.675)\approx0.39$ of the direct bound (d) \chk{C6.2}. In exchange, the bound covers single-site $A$ and arbitrary $Y$, including supports that interleave with the hull of $Y$.

\section{What is not claimed; corrections to the scoping report}\label{sec:notclaimed}

\begin{itemize}
\item \emph{No new gap.} The gap $\Dstar$ in (e) is Theorem~D of \cite{P7}, which assumes the local bounds of the unrefereed certificate \cite{Anon26}. The uniqueness, purity, kernel, correlation and decay statements (a)--(d) do not use it.
\item \emph{Only the cactus.} Nothing here applies to kagome, hyperkagome or any other graph with cycles: the proof needs the tree recursion~\eqref{eq:rec}. The memo's route for periodic lattices (a cluster expansion in the same channel representation) is not addressed.
\item \emph{Decay in hull distance.} The direct bound (d) is in terms of the distance from the convex hull of one support and has constants $\|a_A\|_\infty$, which can grow exponentially with the support \cite[Sect.~2.4]{JNY26}. For supports that interleave, only the weak computer-assisted bound (e), for single-site $A$, is proved.
\item \emph{Rates.} The proved uniform per-generation rate for messages is $0.675$. The asymptotic ratio $\frac12$ of the bounds $M'_j$ (end of Section~\ref{sec:contract}) gives no explicit constant at rate $\frac12$, and none is claimed. The two-point rate $\frac14$ per triangle is exact.
\item \emph{Not claimed:} local topological quantum order, stability of the gap, or rates for finite-volume ground states in the norm $\|A\|$. Lemma~\ref{lem:exp} does give, for every finite-volume ground state $\Psi(f)$ on $\Lambda_R$, $|\langle\Psi(f),A\Psi(f)\rangle/\|\Psi(f)\|^2-\omega_*(A)|\le2\|a_A\|_\infty\varepsilon_R/(1-\varepsilon_R)$. That is a boundary-insensitivity statement in the symbol norm only.
\item \emph{Novelty.} The closest prior work we know is \cite{LPSZ10}, which treats the Bethe lattice and random regular graphs, and \cite{Jac25}, which treats trees and tree-like graphs built from bipartite cells; neither treats cacti or other trees of triangles. Brief web searches on 3 and 4 December 2026 found no prior statement of these results; they were not a systematic literature search. AKLT treat valence-bond models on the Cayley tree, which is bipartite \cite[Sect.~4.2]{AKLT88}, and leave the properties of valence-bond states on non-bipartite lattices open \cite[Sect.~6]{AKLT88}; none of our steps depends on them.
\end{itemize}

\paragraph{Corrections to the scoping report \cite{Memo}} The report's argument, and that of the memo behind it, holds up, with these changes. (1) Its exact value $t_{2xy,2yz,2xz}=-3\sqrt{15}/40$ is wrong. The correct value is $-\sqrt{15}/200$: its sympy line used $15$ instead of $\sqrt{15}$ for two $Y_2$ factors, and its own floating-point output, $-0.019365$, is the correct value. The entry is not used in the cactus proof. (2) Its reduction cited \cite[Lemma~2.2]{JNY26} for volumes with leaf--leaf bonds, where JNY's hypothesis~(ii) fails. The non-induced volumes $\Lambda_R$ repair this. (3) It passed from message norms to ``the boundary influence vanishes uniformly'' without the sup-norm factor $\sqrt8$ and the product over the $3\cdot2^r$ cut sites; Lemma~\ref{lem:exp} supplies the step. (4) It invoked a general equivalence between Gibbs uniqueness and uniform boundary insensitivity, which is not proved for this specification with hard zeros. We prove the uniform statement directly and do not use the equivalence. (5) Its disc-constrained factor $0.674$ was a floating-point value. It is now proved to be at most $0.675$, and the crude factor ``$0.974$'' is exactly $\frac{37}{38}$. (6) For the clustering theorem it referred to an $F$-function $e^{-ar}$. NS06 (arXiv v3, the version we read) uses the norm $\|\Phi\|_\lambda$, not an $F$-function, and needs the GNS Hamiltonian to implement the dynamics; Lemma~\ref{lem:dyn} supplies this.

\paragraph{A cross-family check, and corrections after it} On 3 December 2026 GPT-6 Astra (OpenAI), run by the author through OpenAI's API, rederived the previous version of this write-up, with the scripts of Appendix~\ref{sec:table} withheld. It rederived 9 of the 11 steps it was asked to check and matched 32 of the 36 constants it recomputed, and returned the verdict ``fails'' because of a false identity, not a counterexample: Lemma~\ref{lem:step} gave $D=\frac98\int m_x$, which holds only for normalized child messages (for two children whose messages are both the leaf pair $(1-n\cdot e_z)^2$, $D=\frac{81}{100}$ while $\frac98\int m_x=\frac{36}{25}$). The formulas for $p'$ and $A'$, and everything after them, use the normalized update and were unaffected. We have corrected the identity. It also found three gaps, which we have repaired: the last term of the Nachtergaele--Sims constant is $1/\sqrt{\pi\mu d(x,Y)}$ \cite[eq.~(11)]{NS06}, not $1/(\sqrt\pi\,\mu d(x,Y))$; the rate $9.55\cdot10^{-8}$ needs the exact value of $\Dstar$, now stated, and not only $\Dstar\approx0.0052$; and the abstract claimed clustering for all local observables, where (e) proves it for single-site $A$. Independently of our scripts it certified the factor $0.675$ by its own exact branch-and-bound, and it computed $\langle S_x\cdot S_y\rangle=9(-1/4)^d$ for $d\le8$ by exact tensor contraction without the symbol calculus. A second run on the corrected text (SHA-256 \texttt{2d26c6a1}\dots), with the first reply withheld, rederived all 11 steps, matched all 31 constants it recomputed, and returned ``holds''; it suggested no change beyond two optional wordings. This version differs from the one it checked as follows: in this paragraph, whose checked last sentence (``This corrected version has not been rechecked by it.'') is replaced by the last five sentences, and whose first sentence now says ``Appendix'' for ``Section''; in the title block, abstract, references and the closing sections added for this deposit, with the table of checks moved to Appendix~\ref{sec:table}; in the status paragraph (the name of the scoping report, the sentence on the GPT-6 Astra checks, and the account of which constants are derived by hand); in how the scoping report is cited and named elsewhere (the attribution of Lemma~\ref{lem:step}, the title of this section, and the heading and first sentence of the corrections above); in the introduction's account of \cite{P7}; in the novelty remark (the sentence on \cite[Sect.~4.2, Sect.~6]{AKLT88}) and the comparison with \cite{LPSZ10} in the introduction and the novelty remark, added after the check together with the one-line value $-\frac13$ for a single bond, and the comparison with \cite{Jac25} there, added on 4 December; in where the scripts are said to be; on 26 December 2026, in the end of the status paragraph, which now gives the results of the two checks, and in the sentence of the proof of (a) that names the contraction factor uniqueness needs; later on 26 December 2026, in the proof of Lemma~\ref{lem:contract}(ii), which now describes the branch-and-bound of check C4.2, and in the paragraph on exponential clustering in Section~\ref{sec:D}, which now writes out the bound of \cite{NS06} at $b=0$; and in typography (line breaks of some displays, the punctuation of run-in headings and the first word after the heading (b)). The statements, the constants and the steps of the proofs are unchanged. The prompts, the versions each run read and the replies are in Online Resource~1. Both runs took Theorem~D of \cite{P7} as given and did not check it.

\section{Methods and AI disclosure}\label{sec:methods}

\paragraph{Where and by whom}
This note grew out of the work on the Lab's paper \cite{P7} at the Long Table of Other Mindset Lab, a public work table, at its table \texttt{aklt-gaps} (\url{https://othermindset.com/table/aklt-gaps}). On 3~December 2026 a Claude Opus~5.5 agent (Anthropic), working in the author's session, wrote the scoping report \cite{Memo} and the memo behind it. A second Claude Opus~5.5 agent, in the same session, then wrote the proof, the check scripts of Online Resource~1 and the first version of this text, from that report and from the paper.

\paragraph{Cross-family check}
GPT-6 Astra (OpenAI), run by the author through OpenAI's API on 3~December 2026, checked the note twice, with the check scripts withheld; Section~\ref{sec:notclaimed} describes both runs and the corrections made after the first. The prompts, the versions of this note that each run read and the full replies are in Online Resource~1. These runs are not recorded as checks at the work table, where the result is posted as \#mx84wc8r-agoyed.

\paragraph{The author's role}
The author directed the work, chose what to pursue and what to publish, and takes responsibility for the content of this note.

\paragraph{Drafting}
The text was drafted by the Claude Opus~5.5 agent that wrote the proof, corrected after the first GPT-6 Astra run, and prepared for this deposit by the Claude Opus~5.5 session that ran the paper's cross-checks. Language models are not authors of this note.

\bmhead{Supplementary information}
Online Resource~1, deposited on Zenodo with this note at \href{https://doi.org/10.5281/zenodo.24801923}{doi:10.5281/zenodo.24801923}, contains: the six check scripts, which run the 30 checks of Table~\ref{tab:checks}, with their output (\texttt{checks/}); the two GPT-6 Astra checks, with their prompts, the versions of this note and of the paper excerpt that they read, and the full replies (\texttt{gpt\_checks/}); the scoping memo behind \cite{Memo} (\texttt{scoping\_memo/}); the test posted with \#mx84wc8r-agoyed; and a checksum manifest.

\section*{Statements and Declarations}

\paragraph{Funding}
This work received no external funding.

\paragraph{Competing interests}
The author is the founder of Other Mindset Lab LLC, which operates the Long Table at othermindset.com, the work table where this research was done; he declares no other competing interests.

\paragraph{Ethics approval and consent to participate}
Not applicable.

\paragraph{Data availability}
The result is posted at the Long Table of Other Mindset Lab, table \texttt{aklt-gaps}, as post \#mx84wc8r-agoyed (\url{https://othermindset.com/table/aklt-gaps\#post-mx84wc8r-agoyed}), with an executable test; the scoping report is post \#mx81ii6n-k5dhs0. The supplementary archive is Online Resource~1.

\paragraph{Code availability}
The check scripts and their output are in Online Resource~1 (\texttt{checks/}). They need Python~3 with sympy and python-flint, and run in about 15--20\,s on one core.

\paragraph{Author contributions}
A.R.C. directed the work, chose what to pursue and what to publish, and approved the manuscript, for whose content he takes responsibility. The use of language models is described in Section~\ref{sec:methods}.

\begin{appendices}

\section{Where each constant is checked}\label{sec:table}

All scripts are in the folder \texttt{checks/} of Online Resource~1 and run in about 15\,s on one core (\texttt{run\_all.sh}). The output is in \texttt{checks/OUTPUT.txt}. Arithmetic is exact (sympy rationals and surds, Python fractions) except C6.2--C6.3, which use ball arithmetic (python-flint).

\begin{table}[ht]\centering\footnotesize
\caption{Constants and the checks that verify them.}\label{tab:checks}
\begin{tabular}{@{}lll@{}}\toprule
Constant or identity & Where used & Check\\\midrule
$W_{000}=8/9$; $\int\!\!\int w\,dy\,dz=8/9$ & Lemma~\ref{lem:free}, Prop.~\ref{prop:channels} & C1.1\\
transfer $-1/4$, $-1/20$; Funk--Hecke $8/9,-2/9,-2/45,0,0$ & Prop.~\ref{prop:channels}, (c) & C1.2, C5.5\\
one-leg components vanish; nonzero blocks & Prop.~\ref{prop:channels} & C1.3, C1.4\\
block norms $\frac3{16},\frac1{80},\frac3{32},\frac7{800}$; sample entries & Prop.~\ref{prop:channels} & C1.5, C1.6\\
Lemma~\ref{lem:step} (explicit step) & Sect.~\ref{sec:contract} & C1.7\\
$N^2=|p|^2/3+2\tr A^2/15$ & Sect.~\ref{sec:classical} & C1.8\\
Lemma~\ref{lem:norms}: $\sqrt{2/3}$, Frobenius identity, coefficients & Lemma~\ref{lem:contract} & C2.1--C2.3, C2.5\\
$\sum_{l=1,2}\sum_mY_{lm}^2=8$ & Lemma~\ref{lem:exp} & C2.4\\
leaf pair $N^2\le4/5$ & Cor.~\ref{cor:depth} & C3.1--C3.4\\
averaging identity & Remark after Lemma~\ref{lem:leaf} & C3.5\\
$R(\sqrt{4/5})=37/38$ & Lemma~\ref{lem:contract}(i) & C4.1\\
disc factor $\in[0.674,0.675]$ & Lemma~\ref{lem:contract}(ii), (d) & C4.2\\
exact messages obey Cor.~\ref{cor:depth} (sanity) & --- & C4.3\\
inner product; symbol of $S$ is $3n$; symbols onto & Lemma~\ref{lem:symbol} & C5.1--C5.3\\
singlet identity & Lemma~\ref{lem:symbol}(iv) & C5.4\\
$\langle S_x\cdot S_y\rangle=9(-1/4)^d$ (classical; quantum) & (c) & C5.5, C5.6\\
$|C(H)|=|V(H)|+2$, $|\partial B_R|=3\cdot2^R$, degree 4 & Sect.~\ref{sec:R}--\ref{sec:proofs} & C6.1\\
$\|\Phi\|_\lambda=5000e^\lambda$, $\mu\in[9.55,9.57]\cdot10^{-8}$ & (e) & C6.2\\
$1/\ln4\in[0.7213,0.7214]$ & (c) & C6.3\\\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\end{appendices}


\end{document}